\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage{aliascnt}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Semi-continuous spectral invariants, II: Neighborhood extension and its obstructions},
  pdfauthor={Yuan Gao},
  pdfsubject={Symplectic geometry},
  pdfkeywords={Floer cohomology, spectral invariants, Novikov field}
}
\usepackage[nameinlink,noabbrev]{cleveref}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{corollary}{theorem}

\aliascntresetthe{corollary}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\newaliascnt{criterion}{theorem}

\aliascntresetthe{criterion}
\crefname{criterion}{criterion}{criteria}
\Crefname{criterion}{Criterion}{Criteria}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\newaliascnt{example}{theorem}

\aliascntresetthe{example}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\newaliascnt{hypothesis}{theorem}

\aliascntresetthe{hypothesis}
\crefname{hypothesis}{hypothesis}{hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\newaliascnt{question}{theorem}

\aliascntresetthe{question}
\crefname{question}{question}{questions}
\Crefname{question}{Question}{Questions}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}

\DeclareMathOperator{\Tel}{Tel}

\DeclareMathOperator{\Int}{Int}

\DeclareMathOperator{\SH}{SH}
\DeclareMathOperator{\SC}{SC}
\DeclareMathOperator{\CF}{CF}

\DeclareMathOperator{\QH}{QH}
\DeclareMathOperator{\coker}{coker}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\N}{\mathbb N}

\newcommand{\kk}{\Bbbk}
\newcommand{\red}{\mathrm{red}}

\newcommand{\cR}{\Lambda_{\ge0}}

\newcommand{\wideTel}{\widehat{\Tel}}
\newcommand{\limone}{\varprojlim\nolimits^{1}}

\newcommand{\slim}{\varinjlim}
\newcommand{\ilim}{\varprojlim}
\numberwithin{equation}{section}
\title[Neighborhood extension and its obstructions]{Semi-continuous spectral invariants, II:\newline Neighborhood extension and its obstructions}
\author{Yuan Gao}
\address{School of Mathematics, Nanjing University, Nanjing, Jiangsu Province 210093, China}
\email{yuangao@nju.edu.cn} \urladdr{}
\date{December 15, 2026}

\begin{document}
\begin{abstract}
We construct a class in relative symplectic cohomology that extends from a neighborhood at every finite valuation cutoff but from no fixed neighborhood before truncation.
The support consists of essential annuli accumulating on a circle in the two-torus.
A convergent series of integral Novikov cocycles assigns distinct coefficients to the annuli.
Every compact neighborhood forces these coefficients to agree on the tail.
Over the Novikov field the class remains at positive distance from the image of each fixed neighborhood in reduced cohomology.

For arbitrary compact supports we prove continuity at finite cutoffs, both for classes and for relations.
We describe the obstruction to extension in the mapping cone of restriction and give lifting criteria under quantitative filling bounds.
The integral criterion uses finite free cohomology, while the field criterion uses finite-dimensional reduced cohomology.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}
Let $K$ be a compact subset of a closed symplectic manifold.
Does every class in relative symplectic cohomology of $K$ extend from a compact neighborhood?
At any finite valuation cutoff the answer is yes.
The neighborhood, however, may shrink as the cutoff increases.
We show on the two-torus that this dependence can prevent extension of a single class.

Consider disjoint essential annuli converging to a circle.
A small neighborhood can separate any prescribed finite collection of the annuli from one another and from the rest.
Yet every fixed neighborhood contains a connected annulus around the limiting circle.
The reduced degree-zero cohomology of this annulus has dimension one over the Novikov field.
A class from this neighborhood must therefore restrict to the same multiple of the unit on all sufficiently late annuli.

\begin{theorem}[Accumulating annuli]\label{thm:intro-nonextension}
Consider the two-torus $M=(\mathbb T^2,dp\wedge dq)$. For $m\ge2$ put $p_m=2^{-m}$ and $I_m=[7p_m/8,9p_m/8]$. Let
\[
 K=(\{0\}\times S^1)\cup\bigcup_{m\ge2}(I_m\times S^1).
\]
With $R=\Lambda_{\ge0}$ over the ground field $\mathbb Q$, there is $x\in \SH_M^0(K;R)$ whose image at every finite valuation cutoff extends from a compact neighborhood of $K$, but which extends from no compact neighborhood.
Its field image $x_\Lambda$ also extends from no neighborhood.
Write $r_{L,K}$ for restriction from a compact neighborhood $L$ to $K$, and $\sigma_K$ for the quotient valuation on cohomology.
For each $L$ there is a finite $B_L$ with
\[
 \sigma_K(x_\Lambda-r_{L,K}y)\le B_L\qquad(y\in \SH_M^0(L;\Lambda)).
\]
Consequently its reduced image lies outside the closure of every fixed neighborhood image.
\end{theorem}
We prove \cref{thm:intro-nonextension} in \cref{thm:accumulating-annuli,prop:annuli-spectral-separation}.
Here and below, \emph{integral} refers to the Novikov valuation ring.
We construct the class by scaling cocycles on finite disjoint unions of annuli into their integral lattices and summing their restrictions.
The obstruction uses only the reduced group on a smooth annulus.

Varolgunes constructed relative symplectic cohomology and its restriction maps \cite{VarolgunesMV}.
We use Groman's reduced theory and smooth-domain calculation \cite{Groman}, together with the chain-level comparisons and products of Abouzaid, Groman and Varolgunes \cite{AGV}.
In the first version of their paper on projective spaces, Dickstein and Ganor deduced neighborhood continuity for standard balls and conjectured it for arbitrary compact subsets \cite[version~1, Section~1.7.4, Conjecture~1.19]{DG}.
Our example disproves surjectivity in that formulation, over the same rational Novikov ring.
Version~2 omits the conjecture.

Write $C_K=\SC_M(K;R)$ for the strict supported complex, and $(C_K)_A=C_K/T^AC_K$ for its quotient at valuation $A>0$. The cutoff is taken on complexes, before cohomology.
\begin{theorem}[Finite-cutoff continuity]\label{thm:intro-cutoff}
If $K_j$ is a decreasing cofinal sequence of compact neighborhoods of $K$, then
\[
 \varinjlim_j H^q((C_{K_j})_A)\ \cong\ H^q((C_K)_A)
 \qquad(A>0).
\]
Thus both classes and relations occur at one neighborhood at each fixed cutoff.
\end{theorem}
Indeed, a completed telescope has finite support modulo $T^A$, and each smooth Hamiltonian strictly negative on $K$ stays negative on a neighborhood.
We apply these observations to cocycles and to primitives in \cref{thm:finite-action-neighborhood}.

For a fixed restriction $f_L:C_L\to C_K$, let $o_{f_L}(x)$ be the class of $(z,0)$ in the mapping cone, where $x=[z]$.
This class vanishes exactly when $x$ extends from $L$.
It has infinite spectral valuation exactly when $x$ extends from $L$ at every cutoff.
The two conditions agree if the cone has closed boundaries.
For a cofinal sequence of neighborhoods we also record the least index $J_x(A)$ at which the class lifts modulo $T^A$.
When each cone has closed boundaries, extension from a single neighborhood is equivalent to boundedness of $J_x$ (\cref{thm:cone-obstruction,thm:one-neighborhood}).

A quantitative source filling bound corrects an approximate lifting cycle to an actual cycle. If full integral target cohomology is finite free with a basis satisfying
\[
 \sigma_K\Bigl(\sum_i\lambda_i x_i\Bigr)\le\min_i\nu(\lambda_i)+D,
\]
then lifts of that basis at one cutoff $A>b+D$, where $b$ is a uniform source filling bound in degree $q+1$, imply surjectivity from one neighborhood.
Over the field, finite-dimensional reduced target cohomology instead gives a reduced surjectivity statement; full surjectivity additionally needs closed target range.
These are \cref{thm:finite-free-lifting,thm:finite-dimensional-lifting}.
Ordinary continuity also requires eventual vanishing of relations, as \cref{thm:ordinary-continuity} makes explicit.

Part~I \cite{PartI} supplies the comparison of strict integral models, the filtration estimates for products and restrictions, and the ambient-unit calculation recalled in \cref{subsec:supported-input}.
After the annulus example we develop the cone and lifting criteria.
The filtered complexes in \cref{sec:countermodels} exhibit three ways continuity can fail, through nonclosed boundaries, shrinking neighborhoods or relations that disappear upon completion.

\subsection*{Acknowledgments and AI Declaration}
The author thanks Yuhan Sun for discussions on most of the questions considered in this paper and for explaining many of the technical aspects of spectral invariants.

ChatGPT drafted most of the text of this manuscript. The text was subsequently checked and revised under the author's direction.

\section{Filtered complexes and supported Floer theory}
\label{sec:filtered}
\subsection{Novikov coefficients and filtrations}

Fix a characteristic-zero field $\kk$. The universal Novikov field is
\[
 \Lambda=\left\{\sum_{j=0}^{\infty}a_jT^{\lambda_j}:a_j\in\kk,\ \lambda_j\in\R,\ \lambda_j\longrightarrow+\infty\right\},
\]
where exponents are locally finite below every real bound and repeated exponents are combined.
Finite sums are allowed.
Its valuation is $\nu(\lambda)=\min\{\lambda_j:a_j\ne0\}$, with $\nu(0)=+\infty$, and its norm is $|\lambda|=e^{-\nu(\lambda)}$.
The valuation ring is $R=\cR=\{\nu\ge0\}$.
Both are complete in the valuation topology.

A valued $\Lambda$-vector space is a vector space $C$ with a non-Archimedean norm, equivalently a function $v:C\to\R\cup\{+\infty\}$ satisfying
\[
 v(x)=+\infty\Longleftrightarrow x=0,\quad
 v(\lambda x)=\nu(\lambda)+v(x),\quad
 v(x+y)\ge\min\{v(x),v(y)\}.
\]
We use complete spaces.
A map has \emph{filtration loss at most $b$} if $v(fx)\ge v(x)-b$.
A map of loss zero is called contractive.
A filtered cochain complex has a contractive differential.
All completions and closures below are degreewise; parity-graded complexes can be treated in exactly the same way.

For an integral complex $C$ over $\cR$, we use a fixed complete lattice with filtration $F^AC=T^AC$ for $A\ge0$.
Its elements have nonnegative valuation.
Examples include finite free lattices and their completed direct sums.
Reduction at action $A$ means
\begin{equation}\label{eq:integral-truncation}
 C_A=C/T^AC.
\end{equation}
This is not the quotient of a $\Lambda$-vector space by the ideal $T^A\Lambda$, which would be zero. Whenever an integral action quotient is used, its lattice is part of the data.

\subsection{Full and reduced cohomology}

Let $C$ be a complete filtered complex over $\Lambda$, or a complete integral lattice over $\cR$.
Put $Z^q=\ker d^q$ and $B^q=\im d^{q-1}$.
The subspace $Z^q$ is closed, but $B^q$ need not be.
Since $d^2=0$ and $d$ is continuous, $\overline{B^q}\subset Z^q$.

\begin{definition}\label{def:intrinsic}
For $x=[z]\in H^q(C)$, its intrinsic spectral valuation is
\begin{equation}\label{eq:intrinsic}
 \sigma_C(x)=\sup_{b\in C^{q-1}}v(z+db).
\end{equation}
The same notation is used on $H^{\red,q}(C)=Z^q/\overline{B^q}$.
\end{definition}

\begin{proposition}\label{prop:reduced-norm}
The value \eqref{eq:intrinsic} is independent of the representative and equals minus the logarithm of the quotient seminorm. It is unchanged by passage to reduced cohomology. In particular,
\begin{equation}\label{eq:infinite-reduced}
 \sigma_C(x)=+\infty
 \quad\Longleftrightarrow\quad
 x\text{ maps to zero in }H^{\red,q}(C).
\end{equation}
Over $\Lambda$, reduced cohomology is a Banach space. If a chain map $f:C\to D$ has filtration loss at most $b$, then
\[
 \sigma_D(f_*x)\ge\sigma_C(x)-b.
\]
\end{proposition}
\begin{proof}
Replacing $z$ by $z+dc$ translates the set of primitives in \eqref{eq:intrinsic}.
The quotient seminorm is $\inf_b\|z+db\|$, and the distance to $B^q$ equals the distance to its closure.
This proves the assertions about the spectral value and \eqref{eq:infinite-reduced}.

For completeness, a Cauchy sequence in a quotient of a Banach space by a closed subspace has a subsequence whose successive differences have norm at most $2^{-m}$.
Choose lifts of these differences with norm at most $2^{1-m}$.
Their series converges in the original Banach space and gives a limit of the subsequence, hence of the original Cauchy sequence.
Apply this to the closed subspace $\overline{B^q}$ of the Banach space $Z^q$.
Finally, $f(z+dc)=fz+d(fc)$ and the filtration estimate imply the map inequality by taking a supremum.
\end{proof}

The use of reduced cohomology here follows \cite{Groman}.
In the supported setting the distinction is also essential in \cite[Section 3.3]{MSV}.
The fact that the entire reduced supported algebra can detect vanishing of the full supported algebra does not identify every individual full class with its reduced image.

\begin{proposition}[Scalar and comparison rules]\label{prop:intrinsic-rules}
The full and reduced spectral valuations satisfy
\[
 \sigma_C(x+y)\ge\min\{\sigma_C(x),\sigma_C(y)\},
 \qquad \sigma_C(0)=+\infty.
\]
Over $\Lambda$, $\sigma_C(\lambda x)=\nu(\lambda)+\sigma_C(x)$ for every $\lambda\ne0$. Over an integral lattice the general statement is only
\[
 \sigma_C(\lambda x)\ge\nu(\lambda)+\sigma_C(x)\qquad(\lambda\in R\setminus\{0\}).
\]
Equality holds for units. It also holds, for full cohomology in degree $q$, when the lattice is torsion-free, has $F^AC=T^AC$, and $\im d^{q-1}\cap\lambda C^q=\lambda\im d^{q-1}$.

Suppose chain maps $f:C\to D$ and $g:D\to C$ have losses at most $b$ and $c$, respectively, and $g_*f_*x=x$. Then
\[
 \sigma_C(x)-b\le \sigma_D(f_*x)\le\sigma_C(x)+c.
\]
This applies to full or reduced classes when the displayed cohomological identity holds there. In particular contractive homotopy inverse maps induce spectral isometries.
\end{proposition}
\begin{proof}
Choose representatives of the two classes above any respective finite levels below their suprema; their sum proves the ultrametric assertion.
Multiplication by $\lambda$ sends representatives of $x$ to representatives of $\lambda x$, giving the scalar inequality.
Over the field, or for a unit, division gives the reverse inequality.

For the saturation assertion, write $r=\nu(\lambda)$.
A representative $\lambda z+db$ of valuation greater than $r$ belongs to $\lambda C^q$.
Thus $db\in\lambda C^q$, and saturation writes $db=\lambda dc$ for an integral $c$.
Division gives the representative $z+dc$ of $x$ with valuation $v(\lambda z+db)-r$.
If $\sigma_C(\lambda x)>r$, apply this at every level strictly between $r$ and that supremum.
If $\sigma_C(\lambda x)\le r$, the scalar lower bound and nonnegativity of $\sigma_C(x)$ force equality with $r$ and $\sigma_C(x)=0$.
Finally the comparison inequalities follow by applying the map inequality of \cref{prop:reduced-norm} first to $f$ and then to $g$.
\end{proof}

The integral scalar inequality can be strict.
For the two-term complex $R\xrightarrow{T^r}R$, with $r>0$, the class of $1$ has spectral valuation zero, while multiplication by $T^r$ makes it zero and hence gives spectral valuation $+\infty$.
No field-like scalar identity on integral torsion classes is available.

\begin{definition}[Filling bound]\label{def:filling}
A filling bound $b\ge0$ in degree $q$ means that, for every nonzero $z\in B^q$ and every $\epsilon>0$, there exists $y\in C^{q-1}$ such that
\[
 dy=z,\qquad v(y)\ge v(z)-b-\epsilon.
\]
The infimum of all such $b$ is the boundary depth $\beta_q(C)$. For an integral complex the primitive is required to belong to the integral complex itself.
\end{definition}

\begin{lemma}[Finite filling bound implies closed range]\label{lem:closed-range}
If $\beta_q(C)<\infty$, then $B^q$ is closed. It is enough to have a bound in this one degree.
\end{lemma}
\begin{proof}
Let $z\in\overline{B^q}$.
Choose $z_m\in B^q$ with $v(z-z_m)\ge m$.
Choose one primitive of $z_1$.
For $m\ge1$, the boundary $z_{m+1}-z_m$ has valuation at least $m$, so it has a primitive $u_m$ with $v(u_m)\ge m-b-1$, for a fixed filling bound $b$.
The series of these primitives converges.
Its differential telescopes to $z$, proving that $z$ is a boundary.
\end{proof}

\subsection{The completed telescope}

Let
\[
 C_1\xrightarrow{f_1}C_2\xrightarrow{f_2}C_3\longrightarrow\cdots
\]
be complete filtered complexes and contractive chain maps.
Let $A=\bigoplus_{i\ge1}C_i$ with minimum valuation, and let $s:A\to A$ take the $i$th summand to the $(i+1)$st by $f_i$.
The algebraic telescope is
\begin{equation}\label{eq:telescope-differential}
 \Tel_{\mathrm{alg}}(C_i)=A\oplus A[1],\qquad
 d_T(a,b)=(da+(s-\id)b,-db).
\end{equation}
Here the label $\mathrm{alg}$ means the ordinary direct sum.
Its completion $T=\wideTel(C_i)$ is the corresponding $c_0$ direct sum: the valuations of the coordinates tend to $+\infty$.
The differential is contractive.
If the $C_i$ are standard lattices, extending this completed lattice to $\Lambda$ gives the same $c_0$ telescope over $\Lambda$.
Indeed a $c_0$ family has a common finite lower valuation bound and can therefore be multiplied into the integral lattice by a single power of $T$.

For $N\ge1$ let
\[
 T_N=\bigoplus_{i\le N}C_i\ \oplus\ \bigoplus_{i<N}C_i[1].
\]
It is a subcomplex. Write $f_{i,N}=f_{N-1}\cdots f_i$ and $f_{N,N}=\id$. The endpoint map is
\begin{equation}\label{eq:endpoint}
 p_N:T_N\longrightarrow C_N,\qquad
 p_N(a,b)=\sum_{i\le N}f_{i,N}(a_i).
\end{equation}
It is contractive. It is a chain map because the two contributions of each shifted $b_i$ cancel.

To check the completion explicitly, a family $(a_i,b_i)$ is permitted precisely when, for every real $A$, only finitely many coordinates have valuation less than $A$.
Such a family has a common finite lower valuation bound in the field case.
The shift $s$ is contractive and therefore continuous, as is the componentwise differential.
Since $ds=sd$,
\[
 d_T^2(a,b)=\big(d^2a+d(s-\id)b-(s-\id)db,d^2b\big)=0.
\]
For a standard integral lattice $C_i=c_0(I_i,R)$, division by $T^A$ preserves the $c_0$ condition.
Consequently $F^AC_i=T^AC_i$, and the same holds in the completed telescope.
Extending that lattice to $\Lambda$ yields the field telescope: each field-valued $c_0$ family has a lower bound and one scalar shifts the whole family into the lattice.
Conversely a single scalar multiple of an integral $c_0$ family is a field-valued $c_0$ family.
This proves the coefficient identification at the chain level for these lattices.
It makes no assertion about commuting cohomology or an arbitrary inverse limit with scalar extension.

\begin{proposition}[A completed telescope at finite action]\label{prop:cutoff-telescope}
For a ray of complete integral lattices with $F^AC_i=T^AC_i$ and contractive transition maps, there is a natural chain isomorphism
\[
 \wideTel(C_i)/T^A\wideTel(C_i)
 \cong \Tel_{\mathrm{alg}}(C_i/T^AC_i),\qquad A>0.
\]
It induces a natural isomorphism
\[
 H^q(\wideTel(C_i)/T^A)\cong
 \slim_i H^q(C_i/T^AC_i).
\]
Both classes and relations on the left are therefore represented by finite telescope data.
\end{proposition}
\begin{proof}
Modulo $F^A$, every $c_0$ family has only finitely many nonzero coordinates.
Conversely every finite family in the quotients lifts to a finite family in the lattices.
The kernel consists of coordinate families divisible by $T^A$; dividing by this single scalar leaves a $c_0$ family.
This proves the chain isomorphism.

For clarity, the finite telescope endpoint map $p_N$ is a chain homotopy equivalence with the last-summand inclusion $j_N$. Put
\[
 k_N(a,b)=(0,t),\qquad
 t_i=-\sum_{r\le i}f_{r,i}a_r\quad(1\le i<N).
\]
This has degree $-1$. Direct substitution in the differential gives
\[
 d_Tk_N+k_Nd_T=\id-j_Np_N,\qquad p_Nj_N=\id.
\]
Indeed the unshifted coordinates telescope to $a_i$ for $i<N$ and to $a_N-p_Na$ at $N$, while the shifted component is $b_i$.
Thus $H(T_N)\cong H(C_N)$, compatibly with the transition maps.
The algebraic telescope is the filtered union of the $T_N$.
A cycle and a primitive each have finite support, so taking cohomology commutes with this union.
Apply this reasoning to the quotient ray.
\end{proof}

The finite representatives in \cref{prop:cutoff-telescope} solve the cocycle or boundary equation modulo $T^A$.
They need not solve it in the untruncated telescope.

\subsection{The strict supported input}\label{subsec:supported-input}
Let $(M,\omega)$ be closed and connected.
We use contractible Hamiltonian orbits, characteristic-zero ground coefficients and parity grading.
On the torus we use the integral grading from its tangent trivialization; all completions are degreewise.
The virtual Floer construction of \cite[Proposition 3.3]{AGV} applies for general closed $M$ with these coefficients.
The torus also satisfies the direct-transversality hypotheses of \cite{Groman}.

For a nondegenerate smooth Hamiltonian $H:S^1\times M\to\mathbb R$, the energy-weighted complex $\CF(H;R)$ is finite free on the orbit orientation lines.
With $\omega(X_H,\cdot)=dH$, a continuation solution has weight
\[
 T^{E_{\rm top}},\qquad E_{\rm top}=\omega(B)+\int_0^1H_+(t,\gamma_+)dt-\int_0^1H_-(t,\gamma_-)dt.
\]
The Floer energy identity bounds $E_{\rm top}$ below by geometric energy plus $\int\partial_sH_s(u)\,ds\,dt$.
Thus monotone continuation and its coherent monotone homotopies are integral and contractive.
The required parameterized constructions are \cite[Proposition 3.2.13 and Corollary 3.2.14]{VarolgunesMV}, in the virtual coefficient setting of \cite{AGV}.

Set $\chi_K=0$ on $K$ and $+\infty$ outside. A strict acceleration consists of nondegenerate smooth $H_i< H_{i+1}<\chi_K$ increasing to $\chi_K$, and
\[
 \SC_M(K;R)=\wideTel(\CF(H_i;R)),\qquad
 \SC_M(K;\Lambda)=\SC_M(K;R)\otimes_R\Lambda.
\]
In particular $H_i<0$ on $S^1\times K$.
Smooth strict accelerations exist by monotone smoothing of a lower semicontinuous function on compact $S^1\times M$, and are cofinal: for any smooth $G<\chi_K$, the increasing open sets $\{H_i>G\}$ cover the compact time-space manifold, so one is already the entire manifold.
Interleaving two cofinal rays and using coherent monotone comparisons gives a quasi-isomorphism of their algebraic telescopes.
These telescopes and their mapping cones are degreewise free.
By \cite[Proposition 5.30]{AGV}, an acyclic degreewise free complex over the Novikov ring of a field is contractible, in integral or parity grading.
The algebraic comparison is therefore an $R$-linear chain homotopy equivalence before completion.

Every $R$-linear map preserves $T^A$, and the inverse and homotopies extend to completions and reduce modulo $T^A$.
This proves that the supported models and all cutoff complexes have contractive chain homotopy comparisons.
It also provides coherent contractive restrictions $\SC_M(L;R)\to \SC_M(K;R)$ for $K\subset L$.
Applying freeness after completion would be unjustified: completed $c_0$ modules need not be algebraically free.
The operadic comparison \cite[Theorem 1.9]{AGV} is an $R$-linear homotopy equivalence in the present ground-field setting, compatible with restriction by prescribed homotopy.
The marked-cone argument in \cref{subsec:verified-marked-cones} records the exact use of this fact.

The strict convention is part of the integral object: it does not admit a terminal Hamiltonian equal to zero on $K$.
For instance, \cite[Section 3.3.3, equation (3.3.3.3)]{VarolgunesMV} gives $\SH_M(M;R)=H^*(M;\kk)\otimes_\kk\Lambda_{>0}$, rather than the closed unit lattice.
No integral unit is assumed.

Over $\Lambda$, supported cohomology has a unit induced from the ambient unit; restrictions preserve it \cite[Proposition~2.5]{TV}, \cite[Theorems~2.19--2.20]{MSV}.
The operation transferred through \cite[Theorem~1.9]{AGV} and the unital field product both satisfy
\[
 \sigma_K(u*v)\ge\sigma_K(u)+\sigma_K(v).
\]
For the transferred product, integral divisibility in each input gives the estimate, which passes to completions and then to reduced cohomology.
For the unital product, the two input shifts in the raised construction sum to the output shift and cancel \cite[Section~5.4, after Proposition~5.9]{PartI}.
The ambient comparison of Part I identifies the supported value of $a$ with $\sup_{H\le\chi_K}c(a;H)$, with $c(a;0)=\nu_{\QH}(a)$, the minimum coefficient valuation in a ground-field basis, and the valuation-increasing convention.
Only its following consequence is needed here.
\begin{lemma}[Unit normalization]\label{cor:unit}
If the reduced supported unit $1_K$ is nonzero, then $\sigma_K(1_K)=0$.
\end{lemma}
\begin{proof}
Nonzero reduction gives a finite value $s$.
The ambient comparison and constant minorants $-\varepsilon<\chi_K$ give $s\ge0$ by taking $\varepsilon\downarrow0$.
The ambient product inequality of \cite[Proposition~5.9]{PartI} applied to $1*1=1$ gives $s\ge2s$.
Hence $s=0$.
\end{proof}
For the smooth annuli used below, the reduced field telescope is Groman's reduced local theory.
To check the model and signs, choose caps of contractible orbits; on $\mathbb T^2$ their areas are cap-independent.
The generator of action weight $a_H=\int_w\omega+\int H$ corresponds to $T^{a_H}\gamma$ in the energy-weighted complex.
Groman's action and logarithmic valuation are the negatives of this convention \cite[Sections 5.1 and 7.3]{Groman}.
This is a stagewise isometry and intertwines continuation, so the same strict acceleration identifies completed telescopes and their reduced groups naturally.
See also \cite[Remark 2.4]{TV} and \cite[Section 3.3]{MSV}.
No assertion about full annular rank or an integral annulus unit follows from this reduced comparison.

\subsection{Finite-action neighborhood continuity}
\label{subsec:finite-action-neighborhoods}

By \cref{prop:cutoff-telescope}, a completed telescope at a fixed cutoff has the same cohomology as the ordinary direct limit of its smooth cutoff groups.
This controls both classes and relations.

\begin{theorem}[Finite-action neighborhood continuity]\label{thm:finite-action-neighborhood}
Let $K_j$ be a decreasing cofinal sequence of compact neighborhoods of $K$. For every $A>0$ and degree $q$, the natural map
\[
 \varinjlim_j H^q\bigl(\SC_M(K_j;R)/T^A\SC_M(K_j;R)\bigr)
 \longrightarrow
 H^q\bigl(\SC_M(K;R)/T^A\SC_M(K;R)\bigr)
\]
is an isomorphism. Here the complexes use smooth acceleration Hamiltonians strictly negative on the support, and their integral monotone continuation maps and homotopies.
\end{theorem}
\begin{proof}
Fix a cutoff $A$.
By \cref{prop:cutoff-telescope}, the target is the direct limit of the smooth cutoff Floer groups over an acceleration for $K$.
More invariantly, the same group is the direct limit over the directed set
\[
 \mathcal H_K=\{H\text{ smooth and nondegenerate}:H|_{S^1\times K}<0\},
\]
with its monotone continuation maps.
Cofinality of accelerations gives this identification.
All comparisons and homotopies are defined over $R$, so the identifications are compatible with reduction to $R_A=R/T^AR$ and with restriction.

Every $H\in\mathcal H_K$ is strictly negative on $S^1\times K_j$ for all sufficiently large $j$: the open set $\{x\in M:\max_t H(t,x)<0\}$ contains $K$, so cofinality gives the assertion even if $K$ is empty.
Hence $\mathcal H_K$ is the directed union of the $\mathcal H_{K_j}$.
Every smooth cutoff class contributing to the target consequently factors through one neighborhood, proving surjectivity.

For injectivity, let a class at the cutoff for $K_j$ map to zero at $K$.
Represent it at one smooth stage $F\in\mathcal H_{K_j}$ using \cref{prop:cutoff-telescope}.
Vanishing in the target direct limit means that its monotone continuation to some smooth $G\in\mathcal H_K$, with $G\geq F$, is zero.
Choose $k\geq j$ such that $G<0$ on $S^1\times K_k$.
Both the representing stage and this relation then belong to $\mathcal H_{K_k}$.
The original class is therefore zero at the cutoff for the single later neighborhood $K_k$, which is exactly the equivalence relation in the ordinary direct limit.
\end{proof}

The strict inequality on the support is essential to this proof.
A smooth function which merely vanishes on $K$ need not be nonpositive on any neighborhood.
The theorem does not identify cutoff cohomology with a quotient of full cohomology, and it does not imply that an arbitrary completed cocycle is represented by an untruncated finite smooth stage.
Both its neighborhood and its finite smooth stage may depend on $A$.

\section{An obstruction on accumulating annuli}
\label{sec:accumulating-annuli}

The obstruction comes from comparing restrictions to two annuli in the same connected neighborhood.
Throughout this section,
\[
 M=\mathbb T^2=\mathbb R^2/\mathbb Z^2,
 \qquad \omega=dp\wedge dq,
 \qquad R=\Lambda_{\geq0},
\]
where the universal Novikov field $\Lambda$ has coefficient field $\mathbb Q$.
We use contractible Hamiltonian orbits and the integral grading determined by the standard trivialization of $T\mathbb T^2$.
All completions are taken degreewise.
Write $\overline{\SH}_M^q(L;\Lambda)$ for reduced supported cohomology, and write $1_L$ for the full field unit or its reduced image when the meaning is clear.

We first compute the reduced group of one essential annulus.
For the comparison with the field telescope we use \cite[Remark~2.4]{TV} and \cite[Section~3.3]{MSV} as in \cref{subsec:supported-input}.

\begin{lemma}[Essential annuli]\label{lem:essential-annulus-reduced}
Let $I$ be a proper nondegenerate closed interval in the $p$-circle, and put $A=I\times S^1$. Then
\[
 \overline{\SH}_M^0(A;\Lambda)=\Lambda\,1_A,
 \qquad 1_A\neq0.
\]
For nested essential annuli, the restriction map in reduced degree zero sends $\lambda1_A$ to $\lambda1_{A'}$.
\end{lemma}
\begin{proof}
Choose a smooth defining function $H$ for $A$ which depends only on $p$ near $\partial A$, is negative on the interior of $A$, and has nonzero derivative at the two boundary circles.
For sufficiently small $\delta>0$, every level $H^{-1}(a)$ with $0<a<\delta$ is a disjoint union of essential circles.
The Hamiltonian vector field on each such circle is a nonzero multiple of $\partial_q$.
Any periodic trajectory therefore winds nontrivially in the $q$-direction and is not contractible in $M$.
In the contractible sector the contrapositive of \cite[Theorem~2.4(b), proved in Section~10.6]{Groman} now gives
\[
 \overline{\SH}_M^*(A;\Lambda)\cong H^*(A;\Lambda).
\]
We apply that theorem only to this smooth compact domain.
In particular, its degree-zero group is one-dimensional.
By \cite[Theorem~2.1(c),(d)]{Groman}, the ambient unit maps to the unit of this nonzero reduced algebra.
The latter unit is therefore nonzero and spans degree zero.
Under the natural reduced comparison it is the image of the full supported unit.
Restriction preserves units, proving the last assertion.
Notice that this argument requires no isometric identification with ordinary cohomology.
\end{proof}

We also use the finite disjoint-union decomposition
\begin{equation}\label{eq:finite-disjoint-supported}
 \SH_M^q\Bigl(\coprod_{i=1}^r D_i;\Lambda\Bigr)
 \xrightarrow{\ \sim\ }
 \bigoplus_{i=1}^r \SH_M^q(D_i;\Lambda),
\end{equation}
where the $D_i$ are pairwise disjoint closed annuli of the form above and the map is the direct sum of restrictions.
For the finite unions of annuli below, the defining functions can all be taken to depend only on $p$, so they Poisson commute.
The integral Mayer--Vietoris sequence \cite[Theorem~2.18]{MSV}, attributed there to \cite[Theorem~1.3.4]{VarolgunesMV}, applies inductively.
All pairwise intersections are empty, and the supported complex of the empty set is acyclic.
Explicitly, a fixed nondegenerate Hamiltonian plus successively increasing integer constants has continuation shift $s$ raising valuation by one.
The series $\sum_{k\ge0}s^k$ inverts $1-s$, so the empty-support telescope is contractible.
Thus the integral sequence gives \eqref{eq:finite-disjoint-supported} after the flat scalar extension $R\to\Lambda$.
Field units and their restriction compatibility are supplied by \cite[Proposition~2.5]{TV}, or \cite[Theorem~2.19]{MSV}.

\begin{theorem}[Failure of ordinary neighborhood surjectivity]\label{thm:accumulating-annuli}
For $m\geq2$, set
\[
 p_m=2^{-m},\qquad
 I_m=[7p_m/8,9p_m/8],\qquad
 A_m=I_m\times S^1,
\]
and define
\[
 K=(\{0\}\times S^1)\ \cup\ \bigcup_{m\geq2} A_m\subset\mathbb T^2.
\]
There is a class $x\in \SH_M^0(K;R)$ such that:
\begin{enumerate}
\item for every $A>0$, the image of $x$ in $H^0(\SC_M(K;R)/T^A \SC_M(K;R))$ extends from a compact neighborhood of $K$;
\item $x$ does not lie in the image of $\SH_M^0(L;R)$ for any compact $L$ with $K\subset\operatorname{Int}L$;
\item its field image $x_\Lambda\in \SH_M^0(K;\Lambda)$ also extends from no compact neighborhood.
\end{enumerate}
Consequently the ordinary neighborhood direct-limit map
\[
 \varinjlim_{K\subset\operatorname{Int}L}\SH_M^0(L;R)
 \longrightarrow \SH_M^0(K;R)
\]
is not surjective.
\end{theorem}
\begin{proof}
The intervals $I_m$ are pairwise disjoint and converge to $0$, so $K$ is compact.
We first specify actual compact neighborhoods, all of which are finite disjoint unions of essential annuli.
For $j\geq2$ and $2\leq m\leq j$, put
\[
 I_m^{(j)}=
 \left[p_m-\left(\frac18+\frac1{16j}\right)p_m,
       p_m+\left(\frac18+\frac1{16j}\right)p_m\right],
 \qquad
 B_j=[-11p_j/16,11p_j/16],
\]
and set
\[
 N_j=\left(B_j\cup\bigcup_{m=2}^j I_m^{(j)}\right)\times S^1.
\]
These intervals are disjoint.
Indeed, the upper endpoint of the next interval is at most $5p_m/8$, whereas the lower endpoint of $I_m^{(j)}$ is at least $3p_m/4$; the central interval $B_j$ ends strictly below $I_j^{(j)}$.
Each $N_j$ contains $K$ in its interior.
The old intervals shrink as $j$ increases, the new interval is contained in the previous central interval, and $B_{j+1}\subset B_j$.
Hence $N_{j+1}\subset N_j$ and $\bigcap_jN_j=K$.
Since $M$ is compact, this decreasing family is cofinal in the compact neighborhoods of $K$.

By \eqref{eq:finite-disjoint-supported}, choose
\[
 \xi_m\in \SH_M^0(N_m;\Lambda)
\]
whose restriction to $I_m^{(m)}\times S^1$ is its unit and whose restrictions to all the other components of $N_m$ vanish. Choose a degree-zero cocycle
\[
 u_m\in \SC_M^0(N_m;R)\otimes_R\Lambda
\]
representing $\xi_m$. Choose strictly increasing positive integers $a_m$ satisfying
\begin{equation}\label{eq:annulus-source-scaling}
 v(T^{a_m}u_m)\geq m.
\end{equation}
Such integers exist because every $u_m$ has finite valuation.
The scaled cochain $T^{a_m}u_m$ is an actual integral cocycle: the standard integral lattice is the nonnegative coefficient-valuation ball in the field telescope.

Fix a supported integral complex $C=\SC_M(K;R)$ and integral contractive restriction representatives $f_m:\SC_M(N_m;R)\to C$.
We use the same symbol for the scalar extension of $f_m$, so that $T^{a_m}f_m(u_m)=f_m(T^{a_m}u_m)$ is integral.
The series
\begin{equation}\label{eq:annulus-singular-cycle}
 z=\sum_{m\geq2}T^{a_m}f_m(u_m)
\end{equation}
converges in $C^0$, because the valuation of its $m$th summand is at least $m$. Each summand is a cocycle, and the differential is continuous; hence $dz=0$. Define $x=[z]\in H^0(C)$.

For a fixed $\ell\geq2$, functoriality and the choice of $\xi_m$ imply that its restriction to $A_\ell$ is $1_{A_\ell}$ when $m=\ell$, and is zero otherwise.
This includes $\ell>m$, since all such annuli lie in the central component of $N_m$, on which $\xi_m$ vanishes.
The map from $Z^0(C\otimes_R\Lambda)$ to reduced cohomology of $A_\ell$ is continuous since restriction is bounded and the quotient map to reduced cohomology is continuous.
Passing to the limit of the partial sums in \eqref{eq:annulus-singular-cycle} therefore gives
\begin{equation}\label{eq:annulus-evaluations}
 r_{K,A_\ell}^{\mathrm{red}}(x_\Lambda)
   =T^{a_\ell}1_{A_\ell}.
\end{equation}
No limit of primitives is taken here. The equality follows in reduced cohomology from a convergent sequence of cocycles.

Suppose that $x_\Lambda$ extended from a compact neighborhood $L$ of $K$.
Since the compact circle $\{0\}\times S^1$ lies in $\operatorname{Int}L$, there is $\varepsilon>0$ such that the essential annulus
\[
 D=[-\varepsilon,\varepsilon]\times S^1
 \subset\operatorname{Int}L
\]
contains $A_m$ for every sufficiently large $m$.
Restrict a putative lifting class to $D$ and pass to reduced degree-zero cohomology.
By \cref{lem:essential-annulus-reduced}, its value is $\lambda1_D$ for one scalar $\lambda\in\Lambda$.
Further restriction to every sufficiently late $A_m$ gives $\lambda1_{A_m}$.
The two restriction routes from $L$ to $A_m$, through $D$ and through $K$, agree.
Equation \eqref{eq:annulus-evaluations} now implies
\[
 \lambda1_{A_m}=T^{a_m}1_{A_m}
 \qquad\text{for all sufficiently large }m.
\]
The reduced unit of $A_m$ is nonzero over the field, so $\lambda=T^{a_m}$ for every such $m$, contradicting strict increase of the exponents.
This proves the field nonextension assertion.
An integral extension would give a field extension, and is therefore impossible as well.

Finally, fix $A>0$ and choose an integer $n>\max\{A,1\}$.
The finite sum of the integral classes represented by $T^{a_m}u_m$, $2\leq m\leq n$, extends from one common later neighborhood $N_j$: restrict each of the finitely many source classes to that neighborhood and add them.
Its image in $\SH_M^0(K;R)$ is the class of the corresponding partial sum in \eqref{eq:annulus-singular-cycle}.
The remaining tail has valuation at least $n+1>A$ by \eqref{eq:annulus-source-scaling}.
It is zero in $C/T^AC$.
Consequently this actual source cycle supplies a lift of $x_A$ at the desired cutoff.
The index $j$ may depend on $A$.
\end{proof}

\begin{proposition}[Spectral separation from every neighborhood image]\label{prop:annuli-spectral-separation}
Let $x_\Lambda$ be the class constructed above. For every compact neighborhood $L$ of $K$, there is a finite constant $B_L$ such that
\[
 \sigma_K\bigl(x_\Lambda-r_{L,K}(y)\bigr)\leq B_L
 \qquad\text{for every }y\in \SH_M^0(L;\Lambda).
\]
In particular, the reduced image of $x_\Lambda$ lies outside the closure of the image of every such neighborhood.
One may take $B_L=a_m$ for any two indices $m<n$ sufficiently large that $A_m$ and $A_n$ lie in one annulus $D=I\times S^1$ as in \cref{lem:essential-annulus-reduced} contained in $L$.
\end{proposition}
\begin{proof}
For each $m$, define $\lambda_m:\overline{\SH}_M^0(K;\Lambda)\to\Lambda$ by restricting to $A_m$ and writing the result as $\lambda_m(\cdot)1_{A_m}$.
By \cref{cor:unit}, $s_m=\sigma_{A_m}(1_{A_m})=0$: this is the nonzero reduced ambient unit.
Homogeneity of the reduced norm and contractivity of restriction give
\[
 \nu(\lambda_m(v))\geq\sigma_K(v)-s_m.
\]
Thus $\tau_{m,n}=\lambda_m-\lambda_n$ has loss at most $\max\{s_m,s_n\}$.
Choose $m<n$ so late that both test annuli lie in one essential annulus $D\subset\operatorname{Int}L$ surrounding $\{0\}\times S^1$.
Every class from $L$ restricts to a scalar unit on $D$, so $\tau_{m,n}$ annihilates its image.
By \eqref{eq:annulus-evaluations},
\[
 \tau_{m,n}(x_\Lambda)=T^{a_m}-T^{a_n},
 \qquad \nu\bigl(\tau_{m,n}(x_\Lambda)\bigr)=a_m.
\]
Thus $\sigma_K(x_\Lambda-r_{L,K}y)\le a_m+\max\{s_m,s_n\}=a_m$.
The functional $\tau_{m,n}$ vanishes on the closure of the image by continuity, whereas its value on the reduced image of $x_\Lambda$ is nonzero.
\end{proof}

\begin{remark}[Comparison with the continuity conjecture]\label{rem:DG-counterexample}
Conjecture~1.19 of \cite[version~1, p.~28]{DG} uses the universal Novikov valuation ring over $\mathbb Q$ (see Section~1.2 there).
The class in \cref{thm:accumulating-annuli} lies in the full integral group of a compact subset of a closed manifold, precisely the setting of that conjecture.
The failure occurs already in degree zero.
It leaves the computation for standard balls in projective space unchanged.
\end{remark}

\begin{remark}[The role of reduction]\label{rem:annuli-scope}
The finite disjoint decompositions produce the full integral cocycle after scaling and summation.
We pass to reduced cohomology on each test annulus to evaluate its convergent series.
The separation estimate concerns images of genuine cycles.
It does not determine the valuation of the restriction-cone class below, which also allows approximate cycles, or imply that the cone has closed boundaries.
\end{remark}

\section{Spectral obstructions to extension}
\label{sec:extension}

This section concerns complete filtered complexes over $\cR$, with their fixed lattices.
The same cone constructions make sense over $\Lambda$, but the finite-action quotients below are always integral quotients as in \eqref{eq:integral-truncation}.

\subsection{The restriction cone}

Let $f:B\to C$ be a contractive chain map. Define
\begin{equation}\label{eq:cone}
 D_f^q=C^q\oplus B^{q+1},\qquad
 d_{D_f}(z,u)=(d_Cz+f(u),-d_Bu),\qquad
 v_{D_f}(z,u)=\min\{v_C(z),v_B(u)\}.
\end{equation}
For $x=[z]\in H^q(C)$, put
\begin{equation}\label{eq:obstruction}
 o_f(x)=[(z,0)]\in H^q(D_f),\qquad
 \epsilon_f(x)=\sigma_{D_f}(o_f(x)).
\end{equation}
The class $o_f(x)$ is independent of $z$, since changing $z$ by $d_Cv$ changes $(z,0)$ by $d_{D_f}(v,0)$.

\begin{proposition}[A cochain formula]\label{prop:extension-formula}
One has
\begin{equation}\label{eq:epsilon-formula}
 \epsilon_f(x)=\sup_{\substack{u\in B^q\\v\in C^{q-1}}}
 \min\{v_C(z-fu-d_Cv),\ v_B(d_Bu)\}.
\end{equation}
Moreover, $o_f(x)=0$ if and only if $x$ belongs to the image of $H^q(B)\to H^q(C)$.
\end{proposition}
\begin{proof}
Subtracting $d_{D_f}(v,u)$ from $(z,0)$ gives $(z-d_Cv-fu,d_Bu)$, which proves \eqref{eq:epsilon-formula}.
This pair is zero precisely when $u$ is a cycle and $z$ is cohomologous to $f(u)$.
Equivalently, the last assertion is exactness of the cohomology sequence of $B\to C\to D_f$.
\end{proof}

The valuation $\epsilon_f$ measures how well the extension equation and the cycle equation can be solved simultaneously.
At cutoff $A$ we take cohomology of the quotient complex.
A cochain representing a lift there need only satisfy $d_Bu\in T^AB^{q+1}$.

\begin{theorem}[Finite-action and exact extension]\label{thm:cone-obstruction}
Let $x_A$ denote the image of $x$ in $H^q(C/T^AC)$. Then $x_A$ is in the image of
\[
 H^q(B/T^AB)\longrightarrow H^q(C/T^AC)
\]
if and only if $o_f(x)$ maps to zero in $H^q(D_f/T^AD_f)$. Equivalently, the two residual valuations in \eqref{eq:epsilon-formula} can both be made at least $A$.

It follows that every cutoff $A<\epsilon_f(x)$ lifts, and no cutoff $A>\epsilon_f(x)$ lifts. At a finite endpoint $A=\epsilon_f(x)$, lifting need not be attained. Furthermore,
\begin{equation}\label{eq:all-cutoffs}
 \epsilon_f(x)=+\infty
 \quad\Longleftrightarrow\quad
 x_A\text{ lifts for every }A>0
 \quad\Longleftrightarrow\quad
 o_f(x)=0\text{ in }H^{\red,q}(D_f).
\end{equation}
If $\im d_{D_f}^{q-1}$ is closed, these conditions are also equivalent to extension of $x$ in full cohomology. A finite filling bound $\beta_q(D_f)$ is sufficient for this closed-range condition.
\end{theorem}
\begin{proof}
Reduction modulo $T^A$ commutes with the direct sum and differential in \eqref{eq:cone}.
It therefore gives the cone of the reduced map.
Exactness of the cone cohomology sequence proves the first equivalence.
At the cochain level, a lift is a cochain $u$ whose differential is zero modulo $T^A$ and whose image differs from $z$ by an exact cochain modulo $T^A$, giving the residual formulation.

The statements about strict inequalities at the spectral value follow from the supremum in \eqref{eq:epsilon-formula}.
Equation \eqref{eq:all-cutoffs} is then also \cref{prop:reduced-norm}.
If the boundary image of the cone is closed, zero in reduced cone cohomology is the same as zero in full cone cohomology.
Apply \cref{prop:extension-formula}.
The filling-bound assertion is \cref{lem:closed-range}.
\end{proof}
For an example of nonattainment at a positive endpoint, take $f:0\to C$, where $C$ is the completed telescope of the ray $R\xrightarrow{T^{a_i-a_{i+1}}}R$ with $a_i\downarrow0$ strictly, as in \cite[Example~3.7]{PartI}.
A degree-zero cochain $(u_i)$ represents the element $\sum_iT^{a_i}u_i$ of the ideal $\Lambda_{>0}$.
The class corresponding to $T^r$ for $r>0$ has representatives of valuation $r-a_i$ for all $a_i<r$.
None has valuation at least $r$, since every summand would then have valuation strictly above $r$ and their valuations tend to infinity.
Thus every positive cutoff below $r$ lifts from zero, while $r$ itself does not.
\begin{remark}\label{rem:cone-vs-endpoints}
Closed boundary images in $B$ and $C$ alone do not imply the corresponding property in $D_f$.
A map between complexes concentrated in degree zero may have a nonclosed image, and then that image is the boundary image in its cone.
It is the cone condition in \cref{thm:cone-obstruction} that is needed.
Also, vanishing in reduced cone cohomology is not asserted to produce an exact reduced cohomology lift from $B$ without an additional exactness argument.
\end{remark}

\subsection{Control under a change of restriction map}

\begin{proposition}[Homotopy control]\label{prop:cone-homotopy}
Suppose $f_1-f_0=d_Ch+hd_B$, where $h:B\to C$ has degree $-1$ and filtration loss at most $\delta\ge0$. Then
\[
 \Psi:D_{f_0}\longrightarrow D_{f_1},\qquad
 \Psi(z,u)=(z-hu,u)
\]
is a chain isomorphism.
Both $\Psi$ and its inverse have loss at most $\delta$, and $\Psi_*(o_{f_0}(x))=o_{f_1}(x)$.
Hence the two extension spectral numbers differ by at most $\delta$ when finite, and one is infinite if and only if the other is infinite.
A contractive homotopy makes them equal.
\end{proposition}
\begin{proof}
The identity $f_1-f_0=d_Ch+hd_B$ verifies $d\Psi=\Psi d$ directly in \eqref{eq:cone}.
The inverse is $(z,u)\mapsto(z+hu,u)$.
The minimum valuation gives the two loss estimates.
Both maps fix $(z,0)$, and \cref{prop:reduced-norm} gives the inequalities on spectral values.
\end{proof}

Thus contractive coherent Floer restriction data give a well-defined extension spectral number up to the filtered identifications in use.
If one chooses data with a positive loss, that loss is part of the numerical comparison rather than being silently discarded.

\subsection{Marked restriction cones and their model changes}
\label{subsec:verified-marked-cones}

For $R$-linear chain maps $f:C\to D$, $f':C'\to D'$, suppose $u:C\to C'$ and $v:D\to D'$ are integral chain homotopy equivalences and
\[
 vf-f'u=d_{D'}h+hd_C
\]
for an $R$-linear degree $-1$ map $h$. With
\[
 \operatorname{Cone}(f)^q=D^q\oplus C^{q+1},\qquad
 d_f(z,c)=(d_Dz+fc,-d_Cc),
\]
the formula
\begin{equation}\label{eq:verified-cone-comparison}
 P(z,c)=(vz+hc,uc)
\end{equation}
defines an $R$-linear chain map. Substitution shows that its chain-map identity is exactly the displayed square homotopy identity.

The map $P$ is an $R$-linear chain homotopy equivalence, with no new filtration loss.
One direct algebraic verification is to filter $\operatorname{Cone}(P)$ so that its subcomplex and quotient are $\operatorname{Cone}(v)$ and a shift of $\operatorname{Cone}(u)$.
This sequence is split on graded modules.
Both endpoint complexes are contractible.
In general, a degreewise split extension with differential
\[
 \begin{pmatrix}d_A&n\\0&d_B\end{pmatrix}
\]
of two contractible complexes, with contractions $h_A,h_B$, has contraction
\[
 \begin{pmatrix}h_A&-h_An h_B\\0&h_B\end{pmatrix}.
\]
Multiplication and the identity $d_An+nd_B=0$ verify $dH+Hd=1$.
Thus $\operatorname{Cone}(P)$ is contractible, which is equivalent to $P$ being a chain homotopy equivalence.
All entries in this construction are $R$-linear, so all maps and homotopies preserve $T^A$.
They remain so after completion and scalar extension.

For a cycle $z\in D$, the marked obstruction $(z,0)$ maps to $(vz,0)$ under \eqref{eq:verified-cone-comparison}.
Its full cohomology class and spectral valuation are therefore identified by the comparison.
The same is true at every cutoff.
The monotone cubical model supplies these square homotopies for changes of acceleration and restriction data, and the comparison with the AGV model supplies them by \cite[Theorem~1.9]{AGV}.
Consequently marked restriction-cone invariants are intrinsic within the strict integral convention.
An arbitrary unfiltered quasi-isomorphism of endpoints would not suffice for this conclusion.

\subsection{A constructive exact lifting criterion}

The closed-range criterion is qualitative. The following contraction test gives a direct way to verify it and to obtain exact lifts.

\begin{proposition}[Positive-gain correction]\label{prop:neumann}
Let $D$ be a complete filtered complex. Suppose a degree-$-1$ map $h:D\to D$ has loss at most $b$, and
\begin{equation}\label{eq:positive-gain}
 dh+hd=\id-E,\qquad v(Ew)\ge v(w)+\delta
\end{equation}
for some $\delta>0$. Then
\[
 H=h\sum_{m=0}^{\infty}E^m
\]
is a well-defined homotopy of loss at most $b$ satisfying $dH+Hd=\id$. In particular, if $D=D_f$, then $f$ is a chain homotopy equivalence and every cohomology class in $C$ extends to $B$.
\end{proposition}
\begin{proof}
Equation \eqref{eq:positive-gain} implies $dE=Ed$.
The series $S=\sum_{m\ge0}E^m$ converges on every vector and is contractive, since the valuation of its $m$th summand is at least $v(w)+m\delta$.
It commutes with $d$ and satisfies $(\id-E)S=\id$.
Therefore
\[
 d(hS)+(hS)d=(dh+hd)S=(\id-E)S=\id.
\]
The loss of $hS$ is at most $b$.
If the cone of $f$ is contractible, its contraction gives a homotopy inverse to $f$: the component $C\to B$ of the contraction is a chain map, and the two diagonal components of the contraction equation give the two inverse homotopies.
This also proves directly the claimed extension and relation statements.
\end{proof}

A weaker classwise construction is often enough.
If pairs $(u_m,v_m)$ in \eqref{eq:epsilon-formula} have residual valuations tending to infinity and both sequences are Cauchy, then their limits give an exact lift.
Boundedness of these sequences is not a replacement for the Cauchy condition in a non-Archimedean Banach space.

\section{One-neighborhood criteria and ordinary continuity}
\label{sec:continuity}

\subsection{The required neighborhood as a function of action}

Fix a compact $K\subset M$ and a decreasing cofinal family of compact neighborhoods
\[
 K\subset\Int K_j,\qquad K_{j+1}\subset K_j,\qquad \bigcap_jK_j=K.
\]
Set $C_j=\SC_M(K_j;\cR)$ and $C=\SC_M(K;\cR)$.
Let $g_{jk}:C_j\to C_k$ for $j\le k$ and $f_j:C_j\to C$ be coherent contractive restriction maps.
The homotopies for $f_kg_{jk}\simeq f_j$ are contractive.
This ensures that the corresponding restrictions on every action quotient commute on cohomology.

For $x\in H^q(C)$ define
\begin{equation}\label{eq:J-definition}
 J_x(A)=\min\{j:x_A\in\im(H^q(C_j/T^AC_j)\to H^q(C/T^AC))\},
\end{equation}
with value $+\infty$ if the set is empty.
Once a cutoff lifts at one index, it lifts at every later index.
Also $J_x(A)$ is nondecreasing as a function of $A$: a lift at a larger cutoff reduces to a lift at a smaller one.
This quantity depends on the specified neighborhood family; it is not claimed to be independent of its parametrization.

\begin{theorem}[Extension from one neighborhood]\label{thm:one-neighborhood}
Assume $\im d_{D_{f_j}}^{q-1}$ is closed for every $j$. Then the following conditions on $x\in H^q(C)$ are equivalent:
\begin{enumerate}
\item $x$ extends to one compact neighborhood of $K$;
\item $x$ belongs to the image of $H^q(C_j)\to H^q(C)$ for some $j$;
\item $\sup_{A>0}J_x(A)<\infty$.
\end{enumerate}
If $J_x(A)$ is finite for every $A$ but tends to infinity, then $x$ extends at every finite cutoff but not to any neighborhood. This last obstruction requires no closed-range hypothesis.
\end{theorem}
\begin{proof}
Cofinality of the neighborhoods gives (i)$\Leftrightarrow$(ii).
An exact lift at index $j$ reduces at every action cutoff, proving (ii)$\Rightarrow$(iii).
If (iii) holds, choose an integer $j_0$ bounding all the values of $J_x(A)$.
Coherence and restriction show that every cutoff lifts from $C_{j_0}$.
Thus $\epsilon_{f_{j_0}}(x)=\infty$, and the closed-range assumption upgrades this to an exact lift by \cref{thm:cone-obstruction}.
Finally, an actual lift would bound $J_x(A)$, so divergence obstructs extension without any further assumption.
\end{proof}

The theorem separates the two uniformities needed for extension.
The cutoff may require an ever smaller neighborhood, and even a fixed neighborhood may admit arbitrarily accurate approximate lifts without an exact lift if its cone has nonclosed boundaries.
Neither issue is decided by the scalar continuity theorem for ambient classes.

\subsection{Correcting approximate lifts}

The next lemma is the quantitative step behind the finite-generation criteria.

\begin{lemma}\label{lem:correct-approximate}
Let $f:B\to C$ be a contractive chain map and suppose $\beta_{q+1}(B)\le b$. Suppose $z\in Z^q(C)$ and cochains $u\in B^q$, $v\in C^{q-1}$ satisfy
\[
 v_C(z-fu-d_Cv)\ge A,\qquad v_B(d_Bu)\ge A.
\]
Then, for every $\eta>0$, there is an actual cycle $u'\in Z^q(B)$ such that
\begin{equation}\label{eq:correct-approximate}
 \sigma_C([z]-f_*[u'])\ge A-b-\eta.
\end{equation}
The assertion holds over $\Lambda$ and over $\cR$ with the corresponding filling-bound convention.
\end{lemma}
\begin{proof}
The cochain $d_Bu$ is an actual boundary. Choose $w\in B^q$ with $d_Bw=d_Bu$ and $v_B(w)\ge v_B(d_Bu)-b-\eta$; if $d_Bu=0$, take $w=0$. Then $u'=u-w$ is a cycle. The cochain
\[
 z-fu'-d_Cv=(z-fu-d_Cv)+f(w)
\]
has valuation at least $A-b-\eta$. This is a representative of the class in \eqref{eq:correct-approximate}.
\end{proof}

\begin{theorem}[Finite-dimensional lifting over the field]\label{thm:finite-dimensional-lifting}
Let $C_j\to C$ be a compatible system of contractive maps of complete $\Lambda$-complexes. Suppose:
\begin{enumerate}
\item $V=H^{\red,q}(C)$ is finite-dimensional;
\item the $C_j$ have a uniform filling bound $b$ in degree $q+1$;
\item for every cycle $z\in C^q$ and every finite real $A$, an approximate lift as in \cref{lem:correct-approximate} exists at some index $j$.
\end{enumerate}
Then some index $j_0$ maps surjectively from $H^q(C_{j_0})$ onto $V$. If the target boundary image is closed, the same index maps surjectively onto full $H^q(C)$.
\end{theorem}
\begin{proof}
By \cref{lem:correct-approximate}, the union of the images of the $H^q(C_j)$ is dense in $V$: every target class is approximated to arbitrary spectral valuation by an actual image class.
These images are an increasing sequence of $\Lambda$-linear subspaces.
In a finite-dimensional vector space their dimensions reach a maximum at some finite index, after which the images are equal.
That terminal image is a finite-dimensional normed subspace, hence closed by \cref{lem:finite-dimensional-norm}.
Its density implies that it is all of $V$.
If the target boundary image is closed, full and reduced cohomology coincide.
\end{proof}

\begin{theorem}[Finite-free integral lifting]\label{thm:finite-free-lifting}
Let $C_j\to C$ be a compatible system of contractive maps of complete $\cR$-complexes. Suppose:
\begin{enumerate}
\item $H^q(C)$ is a finite free $\cR$-module with basis $x_1,\ldots,x_d$, and its quotient valuation satisfies the upper estimate, for some $D\ge0$,
\begin{equation}\label{eq:finite-free-norm}
 \sigma_C\left(\sum_i\lambda_i x_i\right)\le\min_i\nu(\lambda_i)+D
\end{equation}
for all nonzero coefficient vectors in $\cR^d$;
\item $\beta_{q+1}(C_j)\le b$ for one finite $b$ and every $j$;
\item there is a single cutoff $A>b+D$ such that the reduction of each basis class $x_i$ at cutoff $A$ lifts from some $C_j$ (the index may initially depend on $i$).
\end{enumerate}
Then one index $j_0$ maps surjectively onto $H^q(C)$.
\end{theorem}
\begin{proof}
The assertion is immediate if $d=0$.
Otherwise use the cutoff $A>b+D$ in hypothesis (iii), and choose $0<\eta<A-b-D$.
Apply \cref{lem:correct-approximate} to each basis class.
We obtain actual image classes $y_i$ with
\[
 \sigma_C(x_i-y_i)\ge A-b-\eta>D.
\]
Choose a common later index $j_0$ at which all $y_i$ are represented; only finitely many indices are involved.
By \eqref{eq:finite-free-norm}, every coordinate of $x_i-y_i$ in the chosen basis has valuation at least $A-b-\eta-D>0$.
If $Y$ is the matrix whose columns are the coordinates of $y_i$, then $Y=I-E$ with all entries of $E$ of positive valuation, bounded uniformly away from zero.
The series
\[
 Y^{-1}=\sum_{m=0}^{\infty}E^m
\]
converges in $M_d(\cR)$.
Thus every basis vector is a finite $\cR$-linear combination of the $y_i$, with coefficients given by this inverse matrix.
Their preimages at the single index $j_0$ give the required surjection.
\end{proof}

\begin{remark}
The integral proof uses a basis and the comparison \eqref{eq:finite-free-norm} to obtain a convergent matrix inverse.
Finite generation alone would supply neither ingredient.
The field argument needs only finite-dimensional reduced cohomology, and yields full surjectivity when the target has closed boundaries.
\end{remark}

\subsection{Ordinary direct-limit continuity also controls relations}

In the first version of their paper, Dickstein and Ganor conjectured that for every compact $K$ in a closed symplectic manifold, with $\kk=\Q$, the natural map
\begin{equation}\label{eq:DG-continuity}
 \slim_{K\subset\Int L}\SH_M^q(L;\cR)
 \longrightarrow\SH_M^q(K;\cR)
\end{equation}
is an isomorphism \cite[version~1, Conjecture 1.19, p.~28]{DG}.
The limit in \eqref{eq:DG-continuity} is the ordinary module direct limit.
The criterion below works over any of our characteristic-zero ground fields.
Choosing the cofinal family $K_j$ replaces its source by $\slim_jH^q(C_j)$.

For a class $y\in H^q(C_j)$ whose image in $H^q(C)$ is zero, consider the following uniform relation condition: there is one $k\ge j$ such that the image of $y$ in $H^q(C_k/T^AC_k)$ is zero for every $A>0$.
The index $k$ is not allowed to depend on $A$.

\begin{theorem}[A criterion for ordinary continuity]\label{thm:ordinary-continuity}
Assume that the boundary images in degree $q$ of every $C_j$ and every restriction cone $D_{f_j}$ are closed. Then the natural map
\[
 \slim_jH^q(C_j)\longrightarrow H^q(C)
\]
is an isomorphism if and only if both of the following hold:
\begin{enumerate}
\item for every $x\in H^q(C)$, the function $J_x(A)$ is bounded;
\item every class $y\in H^q(C_j)$ mapping to zero in $H^q(C)$ satisfies the uniform relation condition above.
\end{enumerate}
For the forward implication the closed-range hypotheses are unnecessary. For the reverse implication, condition (i) may instead be replaced by the hypotheses of \cref{thm:finite-free-lifting}.
\end{theorem}
\begin{proof}
An element of an ordinary filtered direct limit is represented at one finite index.
Surjectivity therefore gives an actual finite-index lift of each target class, which bounds $J_x(A)$.
Injectivity says that a class mapping to zero becomes zero at one later index, which implies the uniform relation condition.

Conversely, condition (i) and the closed boundary images in the restriction cones give surjectivity by \cref{thm:one-neighborhood}.
Alternatively, \cref{thm:finite-free-lifting} gives surjectivity directly.
For injectivity, let $y\in H^q(C_j)$ map to zero.
By condition (ii), at some single index $k$ its image is zero at every cutoff.
Its full class in $H^q(C_k)$ therefore has infinite intrinsic valuation.
The boundary image in $C_k$ is closed, so this class is zero.
This is exactly the equivalence relation that makes $y$ zero in the ordinary direct limit.
\end{proof}

The final example in \cref{sec:countermodels} shows why injectivity requires a separate argument.
A nonzero class can survive at every neighborhood and disappear after completion, even when the stages have finite rank and zero boundary depth.

\begin{proposition}[A quantitative sufficient condition for relations]\label{prop:relation-noncollapse}
Let $C_j\to C$ be a system of complete integral complexes for which finite-action neighborhood continuity holds.
Suppose that for every $j$ and $y\in H^q(C_j)$ there is a finite number $B_y$ such that
\[
 g_{jk,*}y\neq0
 \quad\Longrightarrow\quad
 \sigma_{C_k}(g_{jk,*}y)\leq B_y
 \qquad(k\geq j).
\]
Then the ordinary direct-limit map $\varinjlim_jH^q(C_j)\to H^q(C)$ is injective. No closed-range hypothesis is needed for this conclusion.
\end{proposition}
\begin{proof}
Suppose that $y$ maps to zero in $H^q(C)$.
Choose $A>\max\{0,B_y\}$.
Its reduction at cutoff $A$ maps to zero at the target cutoff.
By finite-action neighborhood continuity, that reduced class becomes zero at some fixed later index $k$.
Thus $g_{jk,*}y$ has a representative in $T^AC_k$, and its spectral valuation is at least $A$.
The assumed estimate implies that this later full class is zero.
This is exactly the condition that the class represented by $y$ vanish in the ordinary direct limit.
\end{proof}

The displayed bound prevents the valuation of a nonzero relation from drifting to infinity along the neighborhoods.
It is additional information beyond uniform filling bounds: the ray $R\xrightarrow{T}R\xrightarrow{T}\cdots$ has zero finite-stage boundary depths, but its nonzero images have valuations tending to infinity.

\section{Independent failure mechanisms}
\label{sec:countermodels}

The following filtered complexes separate the hypotheses of the lifting theorems.
In each example we can compute the obstruction directly from the differential or the transition maps.

\subsection{A nonzero class of infinite valuation}

Let $c_0(\N,\cR)$ denote sequences whose valuations tend to infinity, with their minimum valuation. Put
\[
 C^0=C^1=c_0(\N,\cR),\qquad
 d(e_m)=T^m e_m\quad(m\ge1),
\]
and let the other differentials be zero. The vector
\[
 z=(T,T^2,T^3,\ldots)\in C^1
\]
is a cycle.
Its truncation to the first $N$ coordinates is the boundary of $(1,\ldots,1,0,\ldots)$.
These truncations converge to $z$.
But the only possible primitive of $z$ would be $(1,1,1,\ldots)$, which is not in $c_0$.
Therefore
\[
 [z]\ne0\text{ in }H^1(C),\qquad
 \sigma_C([z])=+\infty,\qquad
 [z]=0\text{ in }H^{\red,1}(C).
\]
The boundary depth is infinite: the boundary $T^m e_m$ has valuation $m$ and its unique primitive has valuation zero.

Equivalently, regard the diagonal map $f:c_0(\N,\cR)\to c_0(\N,\cR)$, $f(e_m)=T^m e_m$, as a map between complexes concentrated in degree zero.
Its endpoints have closed boundaries and zero boundary depth.
The cone does not have closed boundaries, and the class $z$ lifts at every finite cutoff but not exactly.
This verifies the distinction in \cref{rem:cone-vs-endpoints}.

\subsection{Unbounded neighborhood indices with zero cone boundary depth}

Let $C_j=\cR^j$ in degree zero and let $C=c_0(\N,\cR)$ in degree zero. All maps are the standard inclusions of the first coordinates. Take $x=(T^m)_{m\ge1}\in H^0(C)$.

For a fixed $j$, the image of $C_j$ in $C$ is closed.
The restriction cone has boundary depth zero, because its differential is an isometric inclusion.
A cochain from $C_j$ can cancel precisely the first $j$ coordinates of $x$, while the remaining tail has valuation $j+1$.
Thus
\begin{equation}\label{eq:escape-profile}
 \epsilon_j(x)=j+1.
\end{equation}
Every finite cutoff lifts from some finite stage, yet $x$ has infinitely many nonzero coordinates and belongs to no finite stage.
Thus $J_x(A)$ is unbounded even though all cones have zero boundary depth.
The example also explains the finite-dimensional or finite-free hypothesis in the lifting theorems.

\subsection{An analytic convergence model}

For $\epsilon\ge0$, define a complete valued $\Lambda$-algebra
\[
 A_\epsilon=
 \left\{\sum_{m\ge0}a_mz^m:\nu(a_m)-\epsilon m\longrightarrow+\infty\right\},\qquad
 v_\epsilon\left(\sum a_mz^m\right)=\inf_m(\nu(a_m)-\epsilon m).
\]
For $\epsilon>0$, inclusion $A_\epsilon\to A_0$ is contractive. Consider
\begin{equation}\label{eq:analytic-series}
 f(z)=\sum_{m=1}^{\infty}T^{\sqrt m}z^m.
\end{equation}
This belongs to $A_0$, but it belongs to no $A_\epsilon$ with $\epsilon>0$, because $\sqrt m-\epsilon m\to-\infty$.
Every polynomial truncation belongs to every $A_\epsilon$, and the truncations converge to $f$ in $A_0$.

Treating these as complexes in degree zero gives an extension failure even though the differentials in the endpoints are zero.
For each fixed $\epsilon>0$, the image is dense and not closed; the cone has a nonzero obstruction class of infinite valuation.
This example is over the field.
The valuations of polynomial lifts in the source norm need not be bounded below uniformly, so no assertion about lifting from its integral unit lattice is being made.
The model separates convergence on a limiting domain from extension to any strictly larger domain, but is not a symplectic counterexample to \eqref{eq:DG-continuity}.

\subsection{Relations can disappear only after completion}

Consider the ray of integral complexes, all concentrated in degree zero,
\begin{equation}\label{eq:relation-ray}
 \cR\xrightarrow{T}\cR\xrightarrow{T}\cR\xrightarrow{T}\cdots.
\end{equation}
Its ordinary cohomology direct limit is nonzero; in fact it is $\Lambda$, by sending $a$ at stage $j$ to $T^{-j}a$.
These maps are compatible, and every element of $\Lambda$ lies in some $T^{-j}\cR$.

In the completed telescope, the shift operator $s$ raises valuation by one.
The inverse of $\id-s$ is the convergent series $\sum_{m\ge0}s^m$.
Consequently the telescope differential $s-\id$ is an isomorphism and the completed telescope is acyclic.
Thus
\[
 \slim_j H^0(C_j)=\Lambda\ne0,
 \qquad H^0(\wideTel(C_j))=0.
\]
Every finite-stage complex has zero boundary depth.
A nonzero class at stage $j$ remains nonzero at every later finite stage, although its valuation grows linearly and it becomes zero at any specified cutoff after a sufficiently large number of transitions.
The required stage depends on the cutoff.
This is precisely the failure of the uniform relation condition in \cref{thm:ordinary-continuity}.

This agrees with finite-stage strictness \cite[Theorem~4.8]{PartI}.
The image in the telescope has infinite valuation, equal to the supremum of the stage values.
The transition maps in \eqref{eq:relation-ray} are linear maps of complexes and do not preserve the ring unit.

\appendix
\section{Finite-dimensional norms and inverse limits}
\label{sec:appendix}

\begin{lemma}\label{lem:finite-dimensional-norm}
Let $V$ be finite-dimensional over a complete non-Archimedean valued field.
Every non-Archimedean norm on $V$ is equivalent to the maximum-coordinate norm in any basis.
In particular, $V$ is complete, every finite-dimensional subspace of a normed space is closed, and every linear functional on $V$ is bounded.
\end{lemma}
\begin{proof}
The upper comparison with the maximum-coordinate norm follows from the triangle inequality.
For the lower comparison use induction on the dimension.
Suppose it holds on a codimension-one subspace $W$ and choose $v\notin W$.
The induction hypothesis makes $W$ complete, hence closed in $V$ with its given norm.
Thus
\[
 d=\inf_{w\in W}\|v-w\|>0.
\]
Indeed, the complement of a closed set contains a ball around $v$. For $x=w+av$ with $a\ne0$, homogeneity gives $\|x\|\ge |a|d$. Also
\[
 \|w\|\le\max\{\|x\|,|a|\|v\|\}
 \le\max\{1,\|v\|/d\}\|x\|.
\]
Combine the last inequality with the lower norm comparison on $W$ and the bound for $|a|$.
This proves the lower comparison on $V$; the case $a=0$ is the induction hypothesis.
Completeness and closedness follow from equivalence with a finite product of complete fields.
A linear functional is bounded in coordinates, hence in the given norm.
No orthogonal basis or extension theorem for functionals is required.
\end{proof}

\subsection{The derived obstruction at infinite action}

Let $C$ be a complete separated $\cR$-complex such that
\begin{equation}\label{eq:complete-lattice}
 C\cong\ilim_{N\ge1} C_N,\qquad C_N=C/T^NC
\end{equation}
degreewise. Standard complete lattices used above have this property. The transition maps $C_{N+1}\to C_N$ are surjective in each degree.

For a tower of modules $A_N$ with maps $p_N:A_{N+1}\to A_N$, let $S$ be the shift on $\prod_N A_N$, $(Sa)_N=p_Na_{N+1}$. Define
\[
 \ilim A_N=\ker(1-S),\qquad
 \limone A_N=\coker(1-S).
\]
For countable towers this is the usual first derived inverse limit.
The exact sequence below is the standard cohomological Milnor sequence, also used explicitly in the proof of \cite[Proposition 6.12]{GVLocality}; we include the argument to fix its relation to infinite spectral valuation.

\begin{proposition}[The inverse-limit exact sequence]\label{prop:milnor}
Under \eqref{eq:complete-lattice}, there is a natural exact sequence
\begin{equation}\label{eq:milnor}
 0\longrightarrow\limone H^{q-1}(C_N)
 \longrightarrow H^q(C)
 \longrightarrow\ilim H^q(C_N)
 \longrightarrow0.
\end{equation}
The kernel of the middle map is precisely
\begin{equation}\label{eq:limone-boundaries}
 \overline{\im d^{q-1}}/\im d^{q-1}.
\end{equation}
Consequently the classes invisible at every finite cutoff are exactly the full cohomology classes of infinite spectral valuation.
\end{proposition}
\begin{proof}
There is a degreewise short exact sequence of complexes
\[
 0\longrightarrow C\longrightarrow\prod_N C_N
 \xrightarrow{1-S}\prod_N C_N\longrightarrow0.
\]
The kernel identification is \eqref{eq:complete-lattice}.
Surjectivity of $1-S$ follows recursively: given $b_N$, choose $a_1$ and then choose $a_{N+1}$ mapping to $a_N-b_N$, using degreewise surjectivity of each transition map.
Products of modules are exact, so the cohomology of the product complex is the product of its cohomologies.
The long exact cohomology sequence gives \eqref{eq:milnor}.

A class $[z]$ maps to zero in every $H^q(C_N)$ exactly when for each $N$ one can choose $u_N\in C^{q-1}$ with $z-du_N\in T^NC$.
This is equivalent to $z\in\overline{\im d^{q-1}}$.
Taking the quotient by actual boundaries gives \eqref{eq:limone-boundaries}, and \cref{prop:reduced-norm} gives the final assertion.
\end{proof}

Applied to the restriction cone, \cref{prop:milnor} identifies the remaining obstruction when a class lifts at every finite cutoff at one fixed neighborhood.
That obstruction is not removed merely by choosing compatible cutoff cohomology classes: it lies in the first derived inverse limit in the preceding degree.
Closed range removes it.
The independent need to keep the neighborhood fixed is not an inverse-limit issue and is exhibited by \eqref{eq:escape-profile}.


\begin{thebibliography}{99}
\interlinepenalty=10000
\raggedright

\bibitem{AGV}
Mohammed Abouzaid, Yoel Groman, and Umut Varolgunes, \emph{Framed $E_2$ structures in Floer theory}, \href{https://doi.org/10.1016/j.aim.2024.109755}{Advances in Mathematics \textbf{450} (2024), 109755}.

\bibitem{DG}
Adi Dickstein and Yaniv Ganor, \emph{Relative symplectic cohomology in complex projective spaces}, \href{https://arxiv.org/abs/2606.17370v1}{arXiv:2606.17370v1} (2026), with a revised \href{https://arxiv.org/abs/2606.17370v2}{version~2}.

\bibitem{PartI}
Yuan Gao, \emph{Semi-continuous spectral invariants, I: Foundations and spectral bounds for complements}, companion manuscript (2026).

\bibitem{Groman}
Yoel Groman, \emph{Floer theory and reduced cohomology on open manifolds}, \href{https://doi.org/10.2140/gt.2023.27.1273}{Geometry \& Topology \textbf{27} (2023), 1273--1390}.

\bibitem{GVLocality}
Yoel Groman and Umut Varolgunes, \emph{Locality of relative symplectic cohomology for complete embeddings}, \href{https://doi.org/10.1112/S0010437X23007492}{Compositio Mathematica \textbf{159} (2023), 2551--2637}, \href{https://arxiv.org/abs/2110.08891v4}{arXiv:2110.08891v4}.

\bibitem{MSV}
Cheuk Yu Mak, Yuhan Sun, and Umut Varolgunes, \emph{A characterization of heaviness in terms of relative symplectic cohomology}, \href{https://doi.org/10.1112/topo.12327}{Journal of Topology \textbf{17} (2024), e12327}, \href{https://arxiv.org/abs/2301.12625v2}{arXiv:2301.12625v2}.

\bibitem{TV}
Dmitry Tonkonog and Umut Varolgunes, \emph{Super-rigidity of certain skeleta using relative symplectic cohomology}, \href{https://doi.org/10.1142/S1793525321500205}{Journal of Topology and Analysis \textbf{15} (2023), 57--105}, \href{https://arxiv.org/abs/2003.07486v2}{arXiv:2003.07486v2}.

\bibitem{VarolgunesMV}
Umut Varolgunes, \emph{Mayer--Vietoris property for relative symplectic cohomology}, \href{https://doi.org/10.2140/gt.2021.25.547}{Geometry \& Topology \textbf{25} (2021), 547--642}, \href{https://arxiv.org/abs/1806.00684v3}{arXiv:1806.00684v3}.

\end{thebibliography}
\end{document}